\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,hmargin=1.0in,top=.85in,bottom=.88in]{geometry}
\usepackage{graphicx,xcolor,caption,fancyhdr}
\usepackage[hidelinks]{hyperref}
\definecolor{spinslate}{HTML}{243D49}
\newcommand{\plate}[3]{\begin{figure}[htbp]\centering
\includegraphics[width=.99\linewidth]{figures/#1.pdf}\caption{#2}\label{#3}\end{figure}}
\hypersetup{pdfsubject={Static covariance of isotropic quantum spins},pdfkeywords={spin structure factor; singlet clusters; quantum marginal problem},pdftitle={Spectral zeros and finite marginal obstructions for isotropic quantum spins},pdfauthor={Mark Gladden - Astra models}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{prop}[theorem]{Proposition}
\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\newcommand{\Smat}{\mathsf S}
\newcommand{\Torus}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ran}{\operatorname{ran}}

\newcommand{\su}{\mathrm{SU}(2)}
\newcommand{\disc}{Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.}
\title{Spectral zeros and finite marginal obstructions for isotropic quantum spins}
\author{Mark Gladden - Astra models\\[2pt]\small EQP.ai research laboratory}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \noindent{\color{spinslate}\rule{\linewidth}{.65pt}}\par
  \vspace{9pt}{\raggedright\LARGE\bfseries\@title\par}
  \vspace{8pt}{\noindent\begin{tabular}[t]{@{}l@{}}\@author\end{tabular}\par}
  \vspace{7pt}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
For a stationary spin-half chain with several sites per cell and global spin-rotation invariance, we classify the singular momenta of the analytic equal-time spin covariance matrix. Every correlated bond fixes the relative phase of the amplitudes of a null vector at its endpoints. On a connected block with nonzero translations around closed walks, the block is singular if and only if the uniform vector is null at zero momentum and the momentum is reciprocal to the cycle-translation subgroup. At each such point the nullspace is one-dimensional and the vanishing eigenvalue is quadratic. With zero cycle translations, the eigenvalues are constant and a null band can be flat. In any dimension, for a stationary mixture of finite-cluster products, a continuous total spin covariance density vanishing at zero has a strictly positive lower limit after summing over the coordinate axes and dividing by squared momentum. No bound on cluster sizes is needed. We also construct positive, trace-consistent triples whose common pair data give strictly positive definite finite covariance matrices but violate a pooled uncertainty inequality on 385 sites. For each integer \(m\ge 2\), a related family has strictly positive, trace-consistent marginals on all sets of at most \(m\) sites but has a finite incompatibility witness on \(O(m^6)\) sites. This size is sufficient, not minimal.
\end{abstract}

\section{What can vanish in a spin structure factor?}
Two spins in a singlet have a perfectly quiet sum. Put one singlet in each cell of a chain, and a probe adding the two spins with equal weights sees no fluctuations at \emph{any} momentum. Now mix two singlet coverings in which one spin can pair either within its cell or across one cell boundary. The same probe is still quiet at zero momentum but now acquires intensity proportional to the square of momentum. In both examples the covariance matrix is positive semidefinite. Positivity alone explains neither the difference between the two spectra nor the power of their first nonvanishing term. Figure~\ref{fig:cover} shows the two coverings and the lower eigenvalue.
\plate{singlet-coverings}{\textbf{Two singlet coverings, two zero types.} For $g=1$, each solid segment is a singlet; shaded columns are unit cells. The top row pairs $A_n$ with $B_n$, the bottom row $B_n$ with $A_{n+1}$. Using the top row alone gives a flat null band (dashed); mixing the two rows with equal probability gives $\lambda_-(k)=(1-|\cos(k/2)|)/4$ (solid). These are matrix eigenvalues, not intensities of a chosen probe.}{fig:cover}

We study the equal-time covariance of the microscopic physical spin, with no ground-state, purity, Hamiltonian, or time-reversal hypothesis. Spin isotropy turns the expected commutator of a spin density with the chirality of \emph{one bond} into a difference of two density weights times the correlation on that bond. This observation gives an inverse-covariance bound (Section~\ref{sec:bond}). In one dimension a zero eigenvalue makes that bound singular unless each correlated pair obeys a phase constraint. Following those constraints once around a translated cycle fixes the momentum. Differentiating around the same cycle prevents the eigenvalue from vanishing to fourth order (Section~\ref{sec:zeros}).

Two other consequences concern the distinction between physical states and proposed two-point data. First, an actual decomposition of a state into products on finite clusters imposes an infrared restriction in every dimension. The bound in Section~\ref{sec:blocks} is a sum over axes and holds even when the block containing a typical site has no finite size moment. Second, the chirality observables of bonds with a common endpoint have a symmetrized covariance determined entirely by pair data. In Section~\ref{sec:star} we use this fact to disprove joint extendibility on a finite interval even though every prescribed small marginal is positive and agrees with the others on overlaps.

\paragraph{Related results.}
The use of an uncertainty inequality to constrain an infrared structure factor appears in Pitaevskii and Stringari~\cite{ps}. Inverse-spectrum tests for rigidity of stationary measures are developed by Lachi\`eze-Rey~\cite{lr}. The Fourier duality used here is of that type. Consistency of phases along cycles is the balance condition familiar from unit-gain graphs~\cite{reff}. Our covariance need not be a graph Laplacian, and the phase constraints must be deduced rather than imposed. Covariance kernels of exact cluster singlets were studied in the factorization setting by Petrovich, Rossignoli, and Canosa~\cite{prc}. Commutators of non-Abelian charge and dipole generators also appear in dynamical conservation arguments~\cite{glorioso}. Our cluster condition follows instead from a zero of a static spectrum. Pauli moment bounds for stars and triangles are established tools in quantum Max Cut~\cite{lee}. The spatial witness below uses that type of moment positivity, not a new hierarchy.

For a noisy singlet, the bond coefficient in Lemma~\ref{lem:bond} is already encoded in the two-qubit quantum Fisher information calculated by Girolami et al.~\cite[Supplement, Eq.~(S4)]{girolami}. Under summable clustering of local observables, the susceptibility form of Ampelogiannis and Doyon~\cite[Eq.~(53), Lemma~D.3]{ad} allows a pointwise comparison of spin and bond-chirality fluctuations; here only the spin two-point density is assumed analytic. On the graph side, Forman's determinant formula for a line-bundle Laplacian gives a quadratic zero from a single cycle with nonzero translation~\cite[Thm.~1]{kenyon}. The bridge to a spin covariance with correlations of either sign is the integrated inverse bound of Proposition~\ref{prop:fourier}, not a Laplacian identity. For the marginal problem, Johnson and Viola~\cite[Thm.~III.1]{jv} characterize when three Werner pair states admit a common extension; our witness concerns pairs on a whole interval.

\section{A local bond bounds the inverse covariance}\label{sec:bond}
Write \(S_i^\alpha=\sigma_i^\alpha/2\) for spin one-half, where
\(\alpha=x,y,z\) and \(\hbar=1\). Write \(\av{\,\cdot\,}\) for expectation. Global \(\su\) invariance makes the single-spin means zero and gives
\(\av{S_i^\alpha S_j^\beta}=\delta_{\alpha\beta}C_{ij}\) at distinct sites, with \(C_{ij}=\av{S_i^z S_j^z}\) and \(C_{ii}=1/4\).
For a real finitely supported \(f\) let \(A_f=\sum_\ell f_\ell S_\ell^z\). On two distinct sites set \(c=C_{ij}\) and \(B_{ij}=S_i^x S_j^y-S_i^y S_j^x\).

\begin{lemma}[The bond inequality]\label{lem:bond}
For every \(f\),
\[
 c^2(f_i-f_j)^2\le v_{ij} f^T C f,\qquad
 v_{ij}=\tfrac18-\tfrac12c .
\]
In finite volume, if \(c\ne0\), \(b=e_i-e_j\) belongs to \(\ran C\) and \(c^2 b^T C^+ b\le v_{ij}\), where \(C^+\) is the Moore--Penrose inverse.
\end{lemma}
\begin{proof}
The Pauli products at the two sites give
\[
 [A_f,B_{ij}]=i(f_i-f_j)(S_i^xS_j^x+S_i^yS_j^y),
 \qquad B_{ij}^2=\tfrac18-\tfrac12S_i^zS_j^z .
\]
Thus the means of \(A_f,B_{ij}\) vanish and the half-commutator expectation divided by \(i\) is \(c(f_i-f_j)\). The first inequality is Robertson's. It forces \(b\perp\ker C\) when \(c\ne0\). Optimizing on the range by diagonalizing \(C\) gives the stated dual form. The pair correlation lies in \([-1/4,1/12]\) since \(3c=\av{\mathbf S_i\cdot\mathbf S_j}\) is between its singlet and triplet eigenvalues. In particular \(v_{ij}>0\). The singlet has \(c=-1/4,\ b^TC^+b=4\) and saturates the bound.
\end{proof}

Group sites as \((n,a)\) with \(n\in\Z\) and \(1\le a\le p\). Assume stationarity under cell translations. With normalized Haar measure \(\dd\mu(k)=\dd k/(2\pi)\) on \(\Torus=\mathbb R/(2\pi\Z)\), put
\[
 C_{ab}(r)=\av{S^z_{0,a}S^z_{r,b}},\quad
 \Smat_{ab}(k)=\sum_{r} C_{ab}(r)e^{ikr},\quad
 \widehat f_a(k)=\sum_n f_{n,a}e^{-ikn}.
\]
Assume that the full matrix spectral measure has density \(\Smat\) relative to \(\mu\), with entries real analytic in the real variable \(k\) (their values may be complex). Exponential decay of the coefficients suffices. In particular, no unrepresented singular spectral measure is allowed. The identity \(C_{ab}(r)=C_{ba}(-r)\) makes the symbol Hermitian. The nonnegative spin variance for real tests, extended to complex tests by summing the variances of their real and imaginary parts, equals \(\int\widehat f^\dagger\Smat\widehat f\dd\mu\). Hence \(\Smat(k)\succeq0\) everywhere by continuity. For a bond \(e=(a,b,r)\), from \((0,a)\) to \((r,b)\), set \(c_e=C_{ab}(r)\) and \(b_e=e_a-e^{-ikr}e_b\).

\begin{prop}[Fourier form with the range condition]\label{prop:fourier}
For a distinct-site bond of nonzero correlation,
\begin{equation}\label{eq:dual}
 c_e^2 \lim_{\epsilon\downarrow0}\int_{\Torus}
 b_e^\dagger(\Smat+\epsilon I)^{-1} b_e\dd\mu\le \tfrac18-c_e/2 .
\end{equation}
The limit equals the integral with \(\Smat^+\) when \(b_e(k)\in\ran\Smat(k)\) almost everywhere. It is infinite if that range condition fails on a set of positive measure.
\end{prop}
\begin{proof}
The bond inequality extends to complex \(f\) by applying it to the real and imaginary parts and adding. Since \(\int b_e^\dagger\widehat f\dd\mu=f_{0,a}-f_{r,b}\), it bounds the squared norm of this functional in the \(\Smat+\epsilon I\) quadratic norm by \(v_{ij}/c_e^2\). For fixed \(\epsilon>0\) this norm is equivalent to the usual vector \(L^2\) norm. Trigonometric polynomials, corresponding to finitely supported tests, are therefore dense. The representing vector is \((\Smat+\epsilon I)^{-1}b_e\), giving the integral in \eqref{eq:dual}. Pointwise spectral decomposition followed by monotone convergence identifies its limit, including the divergent component in a kernel. No inverse at a singular momentum is assumed.
\end{proof}

\section{Zeros of a periodic matrix covariance}\label{sec:zeros}
In the quotient correlation graph the vertices are cell labels. Each nonzero distinct-site \(C_{ab}(r)\) gives an edge from \(a\) to \(b\) labelled \(r\); reversing it changes \(r\) to \(-r\). Multiple edges and loops with \(r\ne0\) must be retained. The full symbol is block diagonal over the connected components \(H\) of this graph. The sum of the signed labels on a closed walk is its translation. Based at any vertex of \(H\), these translations form a subgroup \(g_H\Z\), with \(g_H=0\) for the zero subgroup. A path and its reverse transport a closed walk to another basepoint without changing its translation.

\begin{theorem}[Classification on one connected block]\label{thm:class}
Let \(\Smat_H\) be a block of a realizable analytic spin-half covariance as above.
\begin{enumerate}
\item If \(g_H>0\) and \(\Smat_H(0)\one\ne0\), the block is positive definite for every \(k\). If \(g_H>0\) and \(\Smat_H(0)\one=0\), the block is singular precisely at \(k_0=2\pi j/g_H\) modulo \(2\pi\). Its kernel there is one-dimensional, and its vanishing eigenvalue has the expansion
\[
 \lambda(k)=\gamma(k-k_0)^2+O(|k-k_0|^3),\qquad \gamma>0 .
\]
\item If \(g_H=0\), the block is unitarily equivalent to \(\Smat_H(0)\) for every \(k\). Its eigenvalues are constant, and a singular block has a single flat null band.
\end{enumerate}
These alternatives constrain already realizable covariances; they are not a test sufficient for realizability. At any singular momentum every kernel vector satisfies
\(u_a=e^{ik_0r}u_b\) on all edges of \(H\).
\end{theorem}

\begin{proof}
First fix a null vector \(u\ne0\) at \(k_0\). For any edge the positive-matrix Cauchy--Schwarz inequality yields
\[
 b_e^\dagger(\Smat_H+\epsilon I)^{-1}b_e
 \ \ge\ \frac{|b_e^\dagger u|^2}{u^\dagger\Smat_H(k)u+\epsilon\|u\|^2}.
\]
The nonnegative function \(u^\dagger\Smat_H(k)u\) has a minimum at \(k_0\); analyticity gives \(u^\dagger\Smat_H(k)u=O(|k-k_0|^2)\), including the identically zero case. A nonzero numerator at \(k_0\) would make the integral unbounded as \(\epsilon\downarrow0\), contradicting Proposition~\ref{prop:fourier}. Thus \(b_e(k_0)^\dagger u=0\). Connectivity propagates any one component of \(u\) to all others with the same magnitude. Consequently no component vanishes and the kernel dimension is at most one.

Multiplying the edge phases around a closed walk of translation \(\ell\) shows that \(e^{ik_0\ell}=1\). Conversely, if \(k_0\) has this property for all closed walks, one can propagate unit phases \(d_a\) from a base label along paths without ambiguity so that \(d_a=e^{ik_0 r}d_b\). With \(D=\operatorname{diag}(d_a)\), every Fourier coefficient gives
\[
 \Smat_H(k_0)=D\Smat_H(0)D^\dagger .
\]
This is a statement about balanced phases, not a guarantee of a zero. At \(k=0\) the necessary phase constraint is uniformity. Thus \(\Smat_H(0)\) is singular exactly when it annihilates \(\one\). For \(g_H>0\) the balanced momenta are exactly the stated reciprocal points. At all other momenta the block is positive definite.

At such an isolated zero the simple eigenvalue and a normalized eigenvector \(u(k)\) are analytic locally. For instance the spectral projection obtained by integrating the resolvent around a small circle enclosing just zero is analytic; project \(u(k_0)\) and normalize. Nonnegativity and isolation give an even finite order for \(\lambda\). Suppose it is at least four. Applying the previous bound with \(u(k)\), finiteness forces the analytic mismatch
\[
 d_e(k)=u_a(k)-e^{ikr}u_b(k)
\]
to be \(O(|k-k_0|^2)\) on each edge. Indeed a first-order mismatch gives a nonintegrable inverse square or worse. Choose a finite closed walk of nonzero translation \(\ell\) based at \(a\). Add its edge mismatches with their successive unit phase factors. They telescope to \((1-e^{ik\ell})u_a(k)=O(|k-k_0|^2)\). Its derivative at \(k_0\) is \(-i\ell u_a(k_0)\ne0\). This contradiction proves the positive quadratic coefficient.

If \(g_H=0\), all paths joining two fixed labels have the same translation. There are integer offsets \(t_a\) with \(r=t_a-t_b\) on every edge. The same diagonal conjugation now works with \(d_a(k)=e^{ikt_a}\) for all \(k\). In the lifted graph each connected component contains precisely one translate of each label in \(H\); for example \((n,a)\) has the invariant \(n+t_a\). When \(g_H>0\) a translated cycle can instead be traversed arbitrarily many times, giving infinite lifted components. This describes a graph of \emph{pair correlations}, not a tensor-product decomposition of the state.
\end{proof}

\paragraph{Scalar and probe channels.}
With a single spin per cell and at least one nonzero off-site correlation, \(g_H\) is the greatest common divisor of the correlated distances. The classified scalar zero patterns are attained: put singlet dimers on neighboring sites of each residue class modulo \(g_H\), average independently over the two possible dimer origins, and take the product over residue classes. This is stationary under translation by one original site and has spectrum \((1-\cos(g_H k))/4\). With no off-site correlations the spectrum is the positive constant \(1/4\).

For a measurement vector \(w(k)\) the intensity is \(w^\dagger\Smat w\). Its zero requires that the part of \(w(k_0)\) in each active block lie in that block's kernel. On a connected block this requires matched phases and equal magnitudes. If a real analytic \(w\) (allowing complex components) has nonzero projection at \(k_0\) onto a block with \(g_H>0\), and its total intensity vanishes there, then that intensity has a quadratic zero. Indeed the smallest block eigenvalue provides the quadratic lower bound times the squared block norm of the probe. Nonnegativity and analyticity of the full intensity give the upper bound. An intrinsically vanishing probe or a probe supported at the zero only on flat-band blocks need not obey this conclusion.

\begin{example}[Two choices of singlet partner]
With labels \(A,B\), mix equally a product of \(A_n,B_n\) singlets and a product of \(B_n,A_{n+g}\) singlets for an integer \(g\ge1\). The block and its lower eigenvalue are
\[
 \Smat_g(k)=\tfrac18
 \begin{pmatrix}2&-(1+e^{-igk})\\-(1+e^{igk})&2\end{pmatrix},
 \qquad
 \lambda_-(k)=\tfrac14(1-|\cos(gk/2)|).
\]
Its cycle subgroup is \(g\Z\); the quadratic coefficient at zero is \(g^2/32\).
The unnormalized weights \((1,1)\) give \((1-\cos(gk))/4\) whereas \((1,2)\) gives \(1/4\) at zero. If only the intracell covering is used, the block is the constant singlet covariance. Locally taking \(w(k)=(1,1+k^2)\) then produces the exact intensity \(k^4/4\). This last zero belongs to the probe, not to a dispersing eigenvalue.
\end{example}

\section{What a stationary finite-cluster representation allows}\label{sec:blocks}
Now place one spin of fixed nonzero length \(s\) at each site of \(\Z^d\); here \(s\) need not be one-half. Suppose a translation-invariant law samples a partition into finite blocks \(B\) and a density matrix \(\rho_B\) on every block. Conditional on the draw, the state is the product of the block states. We only require the final averaged state to be \(\su\)-invariant. Neither independence of the sampled blocks nor moment bounds on their sizes or diameters are assumed. Write \(T(k)\) for the density of the summed, connected spin covariance measures over the three components, relative to Haar probability on \(\Torus^d\). Invariance makes this three times the density for a single component.

\begin{theorem}[An infrared obstruction for finite clusters]\label{thm:clusters}
In the representation just described, if the total covariance measure has a continuous density \(T\) with \(T(0)=0\), then
\begin{equation}\label{eq:fatou}
 \liminf_{t\to0}\sum_{\mu=1}^d\frac{T(te_\mu)}{t^2}>0 .
\end{equation}
The lower limit can be infinite. In particular no such representation has \(T(te_\mu)=o(t^2)\) for every coordinate axis.
\end{theorem}
\begin{proof}
For a given block define
\[
 Q_B^\alpha(k)=\sum_{j\in B}e^{-ik\cdot j}S_j^\alpha,\qquad
 V_B(k)=\sum_\alpha
 \left(\av{Q_B^\alpha(k)^\dagger Q_B^\alpha(k)}_B-
             |\av{Q_B^\alpha(k)}_B|^2\right),
\]
where \(\av{X}_B=\tr(\rho_B X)\). Define the nonnegative function
\[
 F(k)=\E\!\left[\frac{V_{B(0)}(k)}{|B(0)|}\right],
\]
with \(B(0)\) the block of the site at the origin. The divisor corrects for sampling one site, not one block. We need \(F\le T\) at each wave vector, not just almost everywhere: the coordinate axes can have Haar measure zero.

Integration of \(V_B/|B|\) over \(k\) leaves the average on-site quantum variance, at most \(s(s+1)\). Tonelli thus gives \(F\in L^1\). Its coefficient at displacement \(r\) is the mean per site of the sum of connected quantum covariances on pairs \(j,j+r\) belonging to the same block. To see the normalization, assign to each such \(j\) its covariance, dividing it equally among all sites of \(B(j)\). Stationarity equates the expected amount sent from the origin to the expected amount received there: this follows by summing \(\E M(0,x)=\E M(-x,0)\) over all sites \(x\) for the resulting transport \(M\). Its expected absolute outgoing mass is bounded for a fixed \(r\). The received amount is exactly the block coefficient divided by \(|B(0)|\), and the sent amount is the covariance from \(0\) to \(r\) inside its sampled block. Fourier coefficient extraction is justified by the integrable block variance.

Conditional on the draw, connected covariances across different blocks vanish by the product assumption, even if the block states are correlated as random variables. The law of total covariance splits the full covariance into the preceding quantum term and the covariance of the sampled site means, which is a positive classical spectral measure. Hence \(F\dd\mu\le T\dd\mu\). Each \(V_B\) is continuous and nonnegative, so Fatou makes \(F\) lower semicontinuous. Any point with \(F>T\) would have an open neighborhood with the same strict inequality by continuity of \(T\). This contradicts measure domination. In particular \(F(0)=0\).

Consequently the block of the origin has zero variance in each of its three total spins \(J_B^\alpha=Q_B^\alpha(0)\) almost surely. By stationarity and countability the same holds for every block in a typical draw. Zero variance makes \(J_B^\alpha\) act as a scalar on the support of \(\rho_B\). Commuting two such actions and using \([J_B^x,J_B^y]=iJ_B^z\), cyclically, shows that all three scalars are zero. The support lies in the singlet space. Every one-site spin mean in such a block therefore vanishes by invariance.

For a fixed finite singlet block set \(D_\mu^\alpha=\sum_{j\in B}j_\mu S_j^\alpha\).
The Taylor expansion of \(Q_B^\alpha(te_\mu)\) on its support has first term \(-itD_\mu^\alpha\), since \(J_B^\alpha\) annihilates the support. Hence
\[
 \lim_{t\to0}\sum_\mu \frac{V_B(te_\mu)}{t^2}
       = L_B,\qquad
 L_B=\sum_{\mu,\alpha}\av{(D_\mu^\alpha)^2}_B .
\]
We claim \(L_B>0\). Otherwise all dipoles as well as all \(J_B^\alpha\) annihilate every vector in the support. Choose a direction \(v\) for which \(x_j=v\cdot j\) are pairwise distinct, avoiding finitely many hyperplanes. Set \(P_q^\alpha=\sum_j x_j^q S_j^\alpha\).
The operators \(P_0^\alpha,P_1^\alpha\) annihilate the support for all \(\alpha\). From
\([P_q^x,P_1^y]=i P_{q+1}^z\) and its cyclic versions the same holds for all \(q\). Inverting the Vandermonde system for \(0\le q<|B|\) makes every single-site spin component annihilate the support. This contradicts \(\sum_\alpha(S_j^\alpha)^2=s(s+1)I\). A shift of origin changes a dipole by a multiple of the total spin, so the result is independent of the chosen coordinates.

For any sequence of nonzero \(t\) tending to zero, \(F\le T\) and Fatou finally give
\[
 \liminf_{t\to0}\sum_\mu T(te_\mu)/t^2
 \ \ge\ \E\!\left[L_{B(0)}/|B(0)|\right]>0 .
\]
The strict positivity uses only positivity almost surely, not a uniform lower bound across finite blocks. We did not differentiate the cluster average.
\end{proof}

\plate{finite-cluster-curvature}{\textbf{Curvature depends on geometry.} Each point is the smallest eigenvalue of $\sum_{\mu,\alpha}(D_\mu^\alpha)^2$ restricted as a quadratic form to the indicated spin-half singlet space. Coordinates have unit lattice spacing; values are totals, not per-site averages. The four-site line gives $5-\sqrt{13}$, whereas the square gives $1$ to the precision shown. The five examples are not a size fit or a uniform lower bound.}{fig:clusters}

\paragraph{Checks and limits of the conclusion.}
On sites \(0,1,2,3\) the unnormalized products of singlets on \((01)(23)\) and \((02)(13)\), with each pair vector \(|01\rangle-|10\rangle\), span the singlet space. Their Gram matrix and total-dipole form are respectively
\[
 G=\begin{pmatrix}4&2\\2&4\end{pmatrix},\qquad
 M=\begin{pmatrix}6&0\\0&24\end{pmatrix}.
\]
Thus \(\det(M-xG)=12(x^2-10x+12)\), and the minimum curvature for the block is \(5-\sqrt{13}>0\) before the per-site normalization. Figure~\ref{fig:clusters} compares this value with four other finite singlet controls.

 If blocks lie in planes perpendicular to a particular axis, the dipole in that direction can be a multiple of total spin. This is why the theorem sums a spanning set of directions. It excludes a specific form of stationary finite-cluster decomposition; it neither classifies entanglement in general nor proves or disproves existence of an unrestricted three-dimensional quartic state.

\section{From positive marginals to a finite contradiction}\label{sec:star}
We return to spin one-half. If several bonds share a site, their symmetrized chirality covariances and their commutators with spin densities are fixed by the isotropic pair marginals. Higher-order correlations of the state need not be isotropic for this test. For an anchor \(i\) and a finite set of distinct leaves \(j\ne i\), abbreviate \(B_j=B_{ij}\) and set
\[
 V_{jl}=\tfrac12\av{B_jB_l+B_lB_j},\qquad
 D_{\ell j}=C_{ij}(\delta_{\ell i}-\delta_{\ell j}).
\]
\begin{lemma}[A pooled uncertainty inequality]\label{lem:pool}
Writing \(C_J\) for the restriction to the leaves \(J\), one has
\begin{equation}\label{eq:star}
 V=\tfrac12\bigl(C_J-\operatorname{diag}(C_{ij}:j\in J)\bigr),\qquad
 (f^TC f)(g^TVg)\ge |f^TDg|^2 .
\end{equation}
In particular the block matrix with diagonal blocks \(C,V\) and off-diagonal blocks \(D,D^T\) is positive semidefinite.
\end{lemma}
\begin{proof}
On a single bond the variance is \(1/8-C_{ij}/2\). For distinct leaves, the squares of \(S_i^x,S_i^y\) contribute a factor \(1/4\) to the corresponding two terms, while their symmetrized cross product at \(i\) vanishes. The remaining expectation is
\(\av{S_j^yS_l^y+S_j^xS_l^x}/4=C_{jl}/2\). The half-commutator of \(A_f\) with \(\sum_jg_j B_j\), divided by \(i\) and averaged, is \(f^TDg\) by Lemma~\ref{lem:bond}. Applying Robertson proves the inequality for arbitrary real \(f,g\). The block quadratic form is nonnegative since \(2|f^TDg|\le f^TCf+g^TVg\). No four-spin expectation on disjoint bonds is being inferred from pair data.
\end{proof}

\subsection{A family of translation-consistent prescribed marginals}
Fix an integer \(R\ge1\) and set
\begin{equation}\label{eq:symbol}
 S_R(k)=A_R\left(1-\frac1R\sum_{a=1}^R\cos(ak)\right)^2,\qquad
 A_R=\frac{R}{2(2R+1)} .
\end{equation}
Its Fourier coefficients \(c_R(-r)=c_R(r)\) have \(c_R(0)=1/4\). For \(r>0\), multiplication of the two finite Fourier sums yields
\begin{equation}\label{eq:weights}
 8R(2R+1)c_R(r)=
 \begin{cases}
 -(2R+r+1),&1\le r\le R,\\
 2R-r+1,&R<r\le2R,\\
 0,&r>2R .
 \end{cases}
\end{equation}
The parenthesis in \eqref{eq:symbol} is positive away from \(k=0\) modulo \(2\pi\), and has a positive quadratic leading term there. Thus \(S_R\) has one quartic zero. In particular \(\sum_r c_R(r)=\sum_r r^2c_R(r)=0\). Every finite covariance restriction \(C_{ij}=c_R(i-j)\) is strictly positive definite: no nonzero finitely supported test has a Fourier polynomial vanishing almost everywhere where \(S_R>0\). By Theorem~\ref{thm:class} these coefficients cannot be the covariance of an infinite stationary isotropic spin-half chain. We next locate a finite obstruction not requiring stationarity of the proposed extension.

For each finite site set \(A\) of size at most \(m\) prescribe
\begin{equation}\label{eq:rho}
 \rho_A=2^{-|A|}\left(I+4\sum_{\{i,j\}\subset A}c_R(i-j)
                   \boldsymbol\sigma_i\cdot\boldsymbol\sigma_j\right).
\end{equation}
The Pauli trace identities give unit trace and \(\av{S_i^\alpha S_j^\beta}=\delta_{\alpha\beta}c_R(i-j)\) for distinct \(i,j\). Tracing out a site removes precisely its pair terms, preserving \eqref{eq:rho} on the remaining set. Translation by \(n\) relabels \(\rho_A\) as \(\rho_{A+n}\) because the coefficients depend only on differences. Since the pair operator has norm three and
\(\delta_R=\max_{r\ne0}|c_R(r)|=(3R+1)/(8R(2R+1))\),
\begin{equation}\label{eq:local}
 2^{|A|}\rho_A\succeq [1-6m(m-1)\delta_R]I .
\end{equation}
This bound is uniform over the positions in \(A\), not just intervals.

\subsection{A rational certificate on an interval}
\begin{theorem}[A 385-site witness]\label{thm:385}
Take \(R=8\) and prescribe \eqref{eq:rho} for every triple, pair and singleton in \(\{-192,\ldots,192\}\). The prescribed states are strictly positive and mutually trace consistent. No density matrix on the interval has even their pair marginals.
\end{theorem}
\begin{proof}
For \(m=3\) the factor in \eqref{eq:local} is \(47/272>0\). If the pair marginals had a joint extension, averaging that extension over global rotations would preserve every pair marginal and give an invariant extension. Lemma~\ref{lem:pool} would then apply with \(C,V,D\) already fixed by the pair data. No translation symmetry of that extension is needed.

Set \(w_r=1088c_8(r)\), including \(w_0=272\), and take anchor \(0\) and leaves \(J=\{r:1\le|r|\le16\}\). Use the integer coefficients
\[
 L=192,\qquad f_j=j(L-|j|)^2\quad(|j|\le L),\qquad
 g_r=w_r r .
\]
Extend \(f\) by zero for the purpose of convolution. Any extension would have density variance \(E=f^TCf\), chirality variance \(V_g=g^TVg\), and half-commutator expectation divided by \(i\) equal to \(H=f^TDg\). For a reproducible integer evaluation put \(h_j=16f_j-\sum_{a=1}^8(f_{j+a}+f_{j-a})\). The square in \eqref{eq:symbol}, Parseval, and \eqref{eq:star} give
\begin{align*}
 E&=\frac{A_8}{16^2}\sum_{j=-L-8}^{L+8}h_j^2
     =\frac{8059401717}{4},\\
 V_g&=\frac{1}{2176}
 \left(\sum_{r,s\in J}w_{r-s}g_rg_s-\sum_{r\in J}w_rg_r^2\right)
 =33927,\\
 H&=\frac{1}{1088}\sum_{r\in J} w_rg_r(f_0-f_r)
       =-\frac{16978035}{2}.
\end{align*}
Here \(w_{r-s}=0\) outside the prescribed coefficient range. One can also evaluate \(1088E=\sum_{|j|\le L}w_0 f_j^2+
2\sum_{r=1}^{16}w_r\sum_{j=-L}^{L-r} f_jf_{j+r}\) directly. The resulting exact margin is
\[
 H^2-EV_g=\frac{7411175204283}{2}>0 ,
\]
contradicting \eqref{eq:star}. The auxiliary \(h_j\) outside the interval encode the quadratic convolution of the test supported inside it; these do not require additional measured spins.
\end{proof}
Figure~\ref{fig:witness} shows how the same test behaves on seven evaluated intervals.

\plate{finite-witness}{\textbf{A finite contradiction for $R=8$.} Left: the nonzero positive-distance coefficients; $c_8(-r)=c_8(r)$ and $c_8(0)=1/4$. Right: the ratio for the stated 32-bond star and density weights. Each point is computed from exact rational inputs, with no line fitted between sizes. Above the dashed line the required inequality fails. The circled 385-site case has ratio $1.0542$ to four decimal places. A point below the line only means that this test did not witness a violation.}{fig:witness}

The integer \(385\) is the size of a sufficient interval, not the smallest support or even the number of strictly nonzero density weights. Pooling matters: for comparison, the same family with only the bond \((0,8)\) and \(f_j=j(2048-|j|)^2\) on \([-2048,2048]\) gives the required variance \(156060000000/696287659963\), already above the available \(297/2176\).

\subsection{A sufficient size for arbitrary marginal order}
\begin{theorem}\label{thm:general}
For each integer \(m\ge2\) there exists a translation-covariant family of strictly positive, mutually trace-consistent marginals on all sets of at most \(m\) sites of \(\Z\), with strictly positive definite finite spin covariances. There is an interval \(I\subset\Z\) on which no state has all the prescribed pair marginals, and
\[
 |I|\le 99{,}532{,}816\,[m(m-1)]^3+1 .
\]
\end{theorem}
\begin{proof}
Use \(R=2m(m-1)\) in \eqref{eq:rho}. Since \(\delta_R\le1/(4R)\), the positivity factor in \eqref{eq:local} is at least \(1/4\). For \(J=\{r:1\le |r|\le 2R\}\), use now the normalized weights
\[
 g_r=c_R(r)r,\qquad
 f_j=f_L(j),\qquad
 f_L(x)=
 \begin{cases}x(1-|x|/L)^2,& |x|\le L,\\0,&|x|>L.\end{cases}
\]
Take an integer \(L\ge4R\). Write \(M_2=\|g\|_2^2=\sum_{r\in J}c_R(r)^2r^2\). There are at least \(R\) signed distances \(R/2\le|r|\le R\) and each has \(|c_R(r)|\ge1/(12R)\) by \eqref{eq:weights}. Therefore \(M_2\ge R/576\). For the reverse estimate \(|c_R(r)|\le1/(4R)\) on the first shell and \(\le1/(8R)\) on the second, which in particular gives \(M_2\le 5R/8\). The compression \(C_J\) has operator norm bounded by \(\sup S_R\le4A_R\le1\). In \eqref{eq:star} these bounds imply
\begin{align}
 V_g&\le\tfrac12(1+\delta_R)M_2\le25R/64,\notag\\
 |H|&=\sum_{r\in J} c_R(r)^2r^2(1-|r|/L)^2
             \ge M_2/4\ge R/2304 .\label{eq:hv}
\end{align}

It remains to make \(E\) small without changing the order of \(|H|\). Write
\[
 u_j=f_j-\frac1{2R}\sum_{a=1}^R(f_{j+a}+f_{j-a}).
\]
The derivative \(f_L'\) is continuous across \(0,\pm L\) and Lipschitz with constant \(4/L\), as is seen by differentiating each polynomial piece. Thus \(|f_L(x+a)-2f_L(x)+f_L(x-a)|\le 4a^2/L\), by integration of the derivative difference. It follows that \(|u_j|\le 2R^2/L\). Its support has at most \(2(L+R)+1\le3L\) sites. Equation~\eqref{eq:symbol} gives
\[
 E=A_R\sum_j u_j^2\le 3R^4/L.
\]
Combining this with \eqref{eq:hv} forces \(EV_g<H^2\) as soon as
\[
 L>\frac{3\cdot25\cdot2304^2}{64}\,R^3=6{,}220{,}800R^3 .
\]
Taking \(L=6{,}220{,}801R^3\) gives the displayed \(2L+1\) sites. Only one pooled test is needed, and it uses at most the declared pair data.
\end{proof}

The quantifiers are essential. The data can change with \(m\), and the sixth power is an upper bound on sufficient spatial support for this construction. For these data every set of at most \(m\) sites does have the prescribed local state. Between that scale and the displayed sufficient size, the proof does not locate the first failure. The successful observables have degrees one and two in the Pauli matrices. Consistency of marginals on small \emph{sets of sites} is therefore different from positivity of a low-degree moment matrix using many sites at once.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. \disc

\end{document}